\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[letterpaper,textwidth=6.18in,textheight=9.02in,centering]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Haohai Li},pdftitle={The cardinalities of spherical 4-designs on the two-sphere}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\Av}{\operatorname{Av}}
\newcommand{\ii}{\mathrm i}

\newcommand{\D}{\mathcal D}
\newcommand{\R}{\mathbb R}
\newcommand{\norm}[1]{\lVert #1\rVert_\infty}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\begin{document}
\begin{center}
{\LARGE\bfseries The cardinalities of spherical 4-designs\\[4pt] on the two-sphere}\\[9pt]
Haohai Li \quad{\small\href{https://orcid.org/0009-0009-9055-5619}{ORCID 0009-0009-9055-5619}}
\end{center}
\begin{abstract}
An equal-weight spherical $4$-design on $S^2$ exists exactly for
$N=12$, $N=14$ or $N\ge16$, even if repetitions are allowed. This
settles the three-dimensional case of Hardin and Sloane's Conjecture~2.
Using Xie's counting method, we exclude thirteen nodes by seven
identities and fifteen by a rational sum-of-squares certificate.
We give quantitative error bounds for both sizes and a Lean~4
formalization of the classification.
\end{abstract}

\section{The spectrum}

Write $\sigma$ for probability area measure on $S^2$ and $\mu$ for the
mean over a nonempty list of $N$ unit vectors in $\R^3$. The list has
strength four if $\mu(f)=\sigma(f)$ for every polynomial of degree at
most four. A design requires distinct entries.

\begin{theorem}\label{main}
A spherical $4$-design on $S^2$ exists precisely for
\[
                   N=12,\quad 14,\quad \text{or}\quad N\ge16 .
\]
Allowing repeated nodes gives the same list of sizes.
\end{theorem}

It may seem surprising that twelve nodes suffice while thirteen fail.
Adding a node changes the weight of every old node. To detect this
dependence on $N$, consider a sum over assignments of $N+1$ functions
to different node indices. The sum is empty. Inclusion and exclusion
express the same sum in terms of moments, some of degree much higher
than four. Our task is to choose functions so that these unknown
moments either cancel or occur with a useful sign.

Hardin and Sloane \cite[Conjecture 2 and Theorem 4]{HS} gave the
positive list and conjectured completeness in this dimension.
Their later paper \cite{HS2} lists 13 and 15 at strength three.
Singh and Parmar \cite[Theorem 1.1 and \S17]{SP} obtained the
minimum 12 and asked about 13 and 15. Glazyrin and Nozaki
\cite[p.~30]{GN} report that their sampled three-point relaxation
leaves both cases undecided.

We use the injection sums of Xie \cite[\S2]{X} and the positivity
test at one marked node in \cite[(4.5) and (5.1)]{X}. The specific
contribution here is to find exact identities at strength four, including
a small test for thirteen nodes and a matrix certificate for fifteen.
At thirteen nodes two squares of global moments suffice. At fifteen
we also evaluate polynomials at a single node and then average over
the choice of that node. The rational data accompanying the paper
form part of the proof.

For $N<9$, exactness is already impossible. Evaluation divided by
$\sqrt N$ is an isometry on the nine-dimensional space of restricted
quadratics, since products have degree at most four. Sections 3 and 4
treat the five remaining exclusions. Section~5 bounds the integration
error. Section~6 constructs the designs. The final two sections explain
how to find the certificates and replay the formal proof.

\newpage
\section{Counting and rotation averaging}

Choose a rotated orthonormal frame. Write $u=x+\ii y$, $v=x-\ii y$,
and $z$ for the third coordinate. For nonzero integers $a$, use
$f_a=u^a$ if $a>0$ and $f_a=v^{-a}$ otherwise. Given a list $A$ of
labels, let $\D_N(A)$ be the sum of $\prod_{j} f_{a_j}(p_{\tau(j)})$
over injections $\tau$ of its positions into the node indices.
Equal labels are distinguishable. Thus $\D_N(A)=0$ if $|A|>N$,
regardless of any coincidences of the $p_i$.

For a linear functional $\nu$ on restricted polynomials with $\nu(1)=1$, write $D_N(A;\nu)$ for
the polynomial obtained by starting with $D_N(\varnothing;\nu)=1$ and
splitting off the block containing one distinguished position $j$,
\begin{equation}\label{rec}
D_N(A;\nu)=
\sum_{j\in B\subseteq A}(-1)^{|B|-1}(|B|-1)!\,N
 \nu\bigg(\prod_{i\in B}f_{a_i}\bigg)D_N(A\setminus B;\nu).
\end{equation}
Here subsets are taken on positions. Then $D_N(A;\mu)=\D_N(A)$.
Indeed, sum over permutations of the positions, with sign, requiring
the node index to be constant along each cycle. For any assignment the
sum of signs over its stabilizer is one if injective and zero otherwise.
A cycle on $B$ has $(|B|-1)!$ orders. This proves \eqref{rec}.

For example, for the two labels $1,-1$ the unrestricted sum includes
the diagonal, which must be subtracted once. This gives
\[
 D_N((1,-1);\mu)=N^2\mu(u)\mu(v)-N\mu(uv)=-2N/3
\]
under degree-two exactness, since $uv=1-z^2$. For $N=1$ this already
contradicts the empty sum. For larger $N$ we need longer lists.

Let $P_l$ be the Legendre polynomial with $P_l(1)=1$. Our functions are
\[
 X_{lm}=u^m\frac{(l-m)!}{l!}P_l^{(m)}(z)\quad(0\le m\le l),
 \qquad X_{l,-m}=(-1)^m\overline{X_{lm}} .
\]
For fixed $m$, the nonangular polynomials have distinct degrees $l-|m|$
with nonzero leading coefficients. Since $uv=1-z^2$, expansion by
descending powers of $z$ gives a basis through any degree bound.
Nonconstant members integrate to zero by the azimuthal integral and
Legendre orthogonality. Set $M_{lm}=\nu(X_{lm})$. In the calculations
we require $M_{00}=1$ and $M_{lm}=0$ for $1\le l\le4$.

Let $\Av$ average over rotations with Haar probability. For a functional
on the fixed sphere, the $M_{lm}$ vary with the frame. On these symbols
use the derivation
\begin{equation}\label{raising}
                E M_{lm}=(l-m)M_{l,m+1},\qquad \Av E F=0
\end{equation}
for every polynomial $F$, using zero at $m=l$. Indeed
$E=u\partial_z-2z\partial_v$ is a complex linear combination of
infinitesimal rotations, as $2\partial_v=\partial_x+\ii\partial_y$.
Its action on $X_{lm}$ for $m\ge0$ follows by differentiation. For
$m=-k<0$, use the Legendre equation differentiated $k-1$ times,
\[
 (1-z^2)P_l^{(k+1)}-2kzP_l^{(k)}
       +(l+k)(l-k+1)P_l^{(k-1)}=0 .
\]
The product rule and rotation invariance give \eqref{raising}.

\newpage
\section{Thirteen nodes: two squares suffice}

Write $(U,V)$ for a list with positive labels the digits of $U$ and
negative labels the negatives of the digits of $V$. Put
\[
 B_l=(2l+1)\Av M_{l0}^{\,2}.
\]
These quantities are nonnegative for real functionals. For a sample
mean they are the usual Legendre powers by the addition formula.
The only fact needed here is the sign.

\begin{lemma}\label{short}
For the seven rows below and every real functional with the stated low
moments, we have
\begin{align*}
 \Av\sum_A w_A D_{13}(A;\nu)
    &=104305205524371884032\\
    &\quad+766122711882242457600\,B_5\\
    &\quad+137233565344176537600\,B_8 .
\end{align*}
\end{lemma}
\begin{center}
\begin{tabular}{@{}ccr@{}}
\toprule $U$ & $V$ & $w_A$ \\ \midrule
1111111 &1111111 & 8351577475591185\\
11111111 &111113 & 17967411147336255\\
11111111 &111122 &$-16897793715792000$\\
111111111 &11115 & 872799820992000\\
111111111 &11124 &$-5781026173824000$\\
111111111 &11133 & 5442272478720000\\
111111111 &12222 &$-621973997568000$\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}
Here and in the next lemma the verification is exact rational
elimination. Expand \eqref{rec}, replacing the mean of each block
$u^i v^j$ by its expansion in $M_{l,i-j}$ from Section 2.
Subtract the claimed right side before applying $\Av$, representing
$B_l$ by $(2l+1)M_{l0}^2$. The constant cancels. For each sorted list
$L$ of remaining orders, collect the coefficient vector $p_L$ on
commutative monomials of angular weight zero, where weight means
the sum of the second indices. All terms have this weight.

For each monomial of orders $L$ and weight $-1$, make one row
by \eqref{raising}, differentiating every occurrence, including repeated
ones. Rational elimination reduces $p_L$ to zero against these rows for
every $L$. Thus the difference is a sum of derivatives. The check is
\texttt{short.py} using \texttt{verify15.py}. Section 4 gives the exact
elimination algorithm. This argument only uses inclusion in the span of
the rows, so completeness of the invariant reduction is unnecessary.
\end{proof}

For example, one elimination row comes from
\[
 E(M_{5,-1}M_{5,0})=6M_{5,0}^{\,2}+5M_{5,-1}M_{5,1}.
\]
Since $M_{5,-1}=-\overline{M_{5,1}}$, the rotation averages of
$6M_{5,0}^{\,2}$ and $5|M_{5,1}|^2$ agree. The elimination uses such
relations without evaluating a rotation integral numerically.

Every row has fourteen positions. At a putative design the left side
vanishes by \eqref{rec}, whereas the right side is strictly positive.
This proves the thirteen-node exclusion without assuming any symmetry.

\newpage
\section{Fifteen nodes: positivity at a marked node}

A single marked point allows inequalities such as
$\mu(|g|^2)\ge|\mu(g)|^2$. Here $g$ may depend on global moments,
which are fixed numbers while we average over the marked point.
We use the matrix version of this observation.

Write $W_b(p)$ for a column of
polynomials with complex values. Its entries are sums of terms
\begin{equation}\label{entry}
          c\, X_{jt}(p)\prod_{(l,m)\in L}M_{lm},
          \qquad j+\sum_{(l,m)\in L}l\le12,\quad l\ge5 .
\end{equation}
For a real functional $\nu$, the $M_{lm}$ are held fixed when applying
$\nu_p$ to an expression in the marked point $p$.

\begin{lemma}\label{fifteen}
The data in \texttt{fifteen.json} satisfy
\[
 \Av\left(\sum_A w_A D_{15}(A;\nu)
        +\sum_b\nu_p\big(W_b(p)^*G_b W_b(p)\big)\right)=-1/8
\]
for real functionals with the stated low moments. There are 42 lists
of sixteen labels and six real symmetric positive definite matrices $G_b$
of sizes $1,6,1,6,5,1$.
\end{lemma}
\begin{proof}
Read each \texttt{counts} pair as a signed list and a rational multiplier.
For each element of \texttt{blocks}, \texttt{gram} is $G_b$ and each list
in \texttt{tests} gives one entry of $W_b$ as triples $[L,[j,t],c]$
in \eqref{entry}. All rational strings denote exact fractions or integers.
Check symmetry and positive successive pivots by ordinary elimination.
Expand each ordered pair of tests with its matrix entry. For conjugation
negate every angular index of one test and multiply by $(-1)$ to the
sum of its original angular indices. Symmetry permits conjugating either
factor. Expand only the two local functions together before taking their
mean. Global moments multiply as formal variables.

Add $1/8$ and the counting terms expanded as in Lemma \ref{short}.
In \texttt{verify15.py} the constant cancels, leaving 4928 monomials in
83 groups of orders, all of angular weight zero and total order at most
24. For each group use the following elimination, also used in
Lemma \ref{short}. Sort pairs $(l,m)$ within monomials and compare
monomials lexicographically.
\begin{enumerate}
\setlength{\itemsep}{1pt}
\item Start with no pivots. For every sorted monomial of these orders
and weight $-1$, apply $E$ by the product rule.
\item While the greatest term has a stored pivot, subtract its
coefficient times that pivot. If the row is nonzero, divide by its
leading coefficient and store it at its greatest term.
\item Apply the same subtraction to the target vector. Require zero.
\end{enumerate}
All groups pass. No harmonic orders are dropped in this check beyond
the imposed moment conditions. Equation \eqref{raising} proves the identity.
\end{proof}
For $\nu=\mu$ from a design, each count vanishes and every marked
mean is nonnegative, contradicting the lemma.

\newpage
\subsection*{Sizes nine through eleven}

For completeness \texttt{short.py} also verifies the following rows by
the same operations. For each $N$, the three weighted counts average
to the quantity in the last column, shown once per group.
\begin{center}\small
\begin{tabular}{@{}rccrl@{}}
\toprule $N$&$U$&$V$&$w_A$&Average of sum\\ \midrule
9&11111&11111&$-133945/39750912$&$1$\\
 &11112&11112&$4375/621108$&\\
 &111111&1113&$-42035/7453296$&\\ \addlinespace
10&111111&11112&$303930495/450939060224$&$1+(194400/47509)B_7$\\
 &111112&11113&$183984291/140918456320$&\\
 &111112&11122&$-49501287/35229614080$&\\ \addlinespace
11&111111&111111&$-556065/407520256$&$1+(1013760/14651)B_5$\\
 &111112&111112&$18225/6367504$&\\
 &1111111&11113&$-844425/356580224$&\\
\bottomrule
\end{tabular}
\end{center}
Again each row has $N+1$ labels. These are alternative proofs of known
exclusions. In particular the ten-point case is due to Gorbachev
\cite{G}, and is also a special case of \cite[Theorem 4.1]{GN}.

\section{Quantitative separation}

Let $\epsilon$ be the operator norm of $\mu-\sigma$ on restricted
polynomials of degree at most four with the $L^2(\sigma)$ norm. It is
unchanged by complexification. For every real list on the sphere,
\[
    \epsilon>10^{-11}\quad(N=13),\qquad
    \epsilon>10^{-17}\quad(N=15).
\]
To prove this, let $\Pi$ project orthogonally onto degrees at most four
and put $\nu=\mu-(\mu-\sigma)\Pi$. Then $\nu$ is real, has the prescribed
low moments and differs from $\mu$ by at most $\epsilon\|f\|_2$ on
any polynomial $f$. It agrees on $X_{lm}$ for $l>4$. Indeed these
functions are orthogonal to lower degrees by azimuthal integration and
integration by parts $|m|$ times against $(1-z^2)^{|m|}$ times a polynomial
of degree below $l-|m|$, using Legendre orthogonality.

Suppose $\epsilon\le e$ for the indicated bound $e$. For a block
$f=u^iv^j$ set $b_f=|\sigma(f)|$ and $h_f=1$ when $i+j\le4$.
Here $b_f=0$ unless $i=j$, in which case the beta integral gives
$4^i(i!)^2/(2i+1)!$. For higher degrees set $b_f=8/15$ and $h_f=2$,
since $|f|\le(1-z^2)^2$ and $\sigma((1-z^2)^2)=8/15$.
For every block $|\mu(f)-\nu(f)|\le e$ by $|f|\le1$.
Use a common base $a_f=\nu(f)$ in low degrees and $a_f=\mu(f)$
in higher degrees. Thus $|a_f|\le r_f=b_f+(h_f-1)e$.

\newpage
In a product of block means expand both endpoints around these bases.
At each block at most one endpoint differs from its base. Hence for
each nonempty subset of error factors at most one of the two expanded
products contributes. The absolute difference is bounded by
\[
 \sum_{I\ne\varnothing} e^{|I|}\prod_{f\notin I}r_f
 =\prod_f(r_f+e)-\prod_f r_f
 \le \prod_f(b_f+h_fe)-\prod_f b_f ,
\]
where even identical factors have separate indices. This argument
uses the same angular frame at both endpoints.

Let $U_A(e)$ denote \eqref{rec} with positive signs, all block means
replaced by $b_f+h_fe$ and initial value one. Since the true counts
vanish, the absolute error in their linear combination is at most
\[
                       \sum_A |w_A|(U_A(e)-U_A(0)).
\]
For fifteen nodes the tests use only unchanged global moments.
Bound each $|X_{lm}|$ by $a_{lm}$, the sum of absolute coefficients of
the polynomial multiplying its angular factor $u^{|m|}$ or $v^{|m|}$.
Let $d_{br}$ bound entry $r$ of $W_b$ by summing
$|c|a_{jt}\prod a_{lm}$ over its terms. The additional error from
changing the marked mean is at most
$e\sum_{b,r,s}|(G_b)_{rs}|d_{br}d_{bs}$.
The script \texttt{gap.py} checks in rational arithmetic that the total
bounds are strictly below the respective constants
$104305205524371884032$ and $1/8$. This contradicts the two identities
since the powers in Lemma \ref{short} are nonnegative and the marked
quadratic forms have nonnegative $\mu$-means.

\section{The allowed sizes}

We include an independent check of the positive direction of
\cite[Theorem 4]{HS}. For twelve nodes normalize the cyclic permutations
of $(0,\pm1,\pm\phi)$, where $\phi=(1+\sqrt5)/2$. Sign symmetry
handles odd powers. Cyclic symmetry gives the coordinate second
moment $1/3$ and fourth moment
$(1+\phi^4)/(3(1+\phi^2)^2)=1/5$. Squaring the unit constraint now gives
all mixed fourth moments $1/15$.

For 14 and 16 through 27 use the following contraction test, adapted
from the regular design certificates of \cite{Li}. At size 14 use
seven representatives and their half-turns $(-x,-y,z)$. At other
sizes take all nodes as representatives. Write $n$ for their number.

\newpage
Take one row $|p_i|^2-1$ per representative and the rows
\[
 \sum_{i=1}^n\big(f(p_i)-\sigma(f)\big),\qquad
 f=x^a y^b z^c,\quad 1\le a+b+c\le4,\quad c\le1 .
\]
At 14 retain just $a+b$ even. The omitted tests then integrate exactly
by symmetry of the full list. These rows suffice by $z^2=1-x^2-y^2$.
The means follow from the same second and fourth moments as above.
Write $F$ for the row map and $J$ for its Jacobian.

With maximum norms and induced matrix norms, the data give a center $P$
and a matrix $R$ satisfying, for $r=10^{-13}$,
\[
 \norm P\le1.001,\qquad \norm R\le100,\qquad
 \norm{F(P)}\le r/2,\qquad \norm{I-J(P)R}\le1/10 .
\]
The full list at $P$ has pairwise distances greater than $200r$ in
maximum norm. The files \texttt{configurations/}$N$\texttt{-4.json}
store $10^{15}P,10^{10}R$ as integer arrays. Length rows come first,
then lexicographic order on $(c,a,b)$. The checker \texttt{positive.py}
verifies all inequalities exactly.

On the $100r$ neighborhood the coordinates have modulus below $1.002$.
In each moment row the sum of absolute second partial derivatives
is at most $27\cdot12\cdot1.002^2<400$, by counting pairs of factors.
The length rows also satisfy this bound. Thus on $\norm u\le r$ the
map $u\mapsto u-F(P+Ru)$ has derivative norm at most
$1/10+400\cdot100^2r<1/2$. It maps the closed ball into itself.
Its fixed point gives a zero with distinct nodes. Adding disjointly
rotated copies of the twelve-point design gives every size from 28
onward, since finitely many collisions can be avoided by a rotation.
This completes the proof of Theorem \ref{main}.

\paragraph{Reproduction.}
Run the following scripts in \texttt{anc/certificates/} with Python 3.9 or later. Start with \texttt{short.py}, then run
\texttt{verify15.py}, \texttt{gap.py} and \texttt{positive.py} in turn.
Only the standard library is needed. The tests use
integer and rational arithmetic. The SDP solver used to find the
matrices plays no role in their verification.

\paragraph{Formal verification.}
Lean 4.29.0 with mathlib verifies Theorem~\ref{main} for all natural
numbers, including the assertion about repeated nodes. The quantitative
bounds of Section~5 are separate rational calculations.
To replay the proof, follow \texttt{anc/README.md}. The top-level
theorem in \texttt{Full.lean} is
\begin{center}\small
\texttt{Spectrum.full\_classification}.
\end{center}
Its only argument is the cardinality. The
definition of area average uses the integral in colatitude and longitude
divided by $4\pi$. The axiom report lists only propositional extensionality,
classical choice and the quotient axiom.

\newpage
\section{Finding the certificates}

The integer weights in Section~3 can be recovered from a small linear
system. Write $[P]$ for the class of a weight-zero polynomial modulo
the span of the derivatives in Section~4, after imposing exactness
through degree four. This is a vector space quotient. Equality of two
classes guarantees equality after averaging. All products are formed before reduction. Write $b_l=(2l+1)M_{l0}^2$.

\paragraph{Start with one side fixed.}
Use $h$ copies of $u$ and $14-h$ powers of $v$. Angular balance
requires the exponents on the second side to sum to $h$. For example,
at $h=8$ we partition eight into six positive parts, giving exactly
$111113$ and $111122$. The search through degree 18 is therefore
\[
\begin{array}{c|r|r|r}
h&7&8&9\\ \hline
\text{partitions}&1&2&5\\
\text{cumulative rank of counts}&1&3&7
\end{array}
\]
Solve in this quotient for unrestricted $w_A$ and nonnegative $c_l$:
\[
  \sum_A w_A[D_{13}(A)]=[1]+\sum_{l=5}^9 c_l[b_l].
\]
Try subsets of the five powers in order of increasing size. The pair
$\{5,8\}$ works. Clearing denominators gives the table in Section~3.
The program \texttt{discover.py} generates the lists and solves this
system without reading any certificate. It checks the answer again
before averaging, using the original derivative rows.

\paragraph{Locate the obstruction.}
At fifteen nodes allow arbitrary positive powers on both sides.
Enumerating pairs of partitions of $h\le12$ with sixteen parts in all,
up to exchanging the sides, gives 134 lists. The rank of the resulting
classes is 42. Adjoining $[1]$ and $[b_5],\ldots,[b_{12}]$ raises the
rank to 51. Thus even an unrestricted linear combination of these
nine classes cannot equal a combination of counts unless all nine
coefficients vanish. This conclusion concerns the stated quotient
and degree bound only.

\paragraph{Enlarge the search.}
The six blocks of Section~4 supply 60 symmetric matrix entries. For
an off-diagonal entry use the column for $|a+b|^2-|a|^2-|b|^2$,
where $a,b$ are the corresponding tests. A numerical semidefinite
search selected the tests. Given these tests, elimination adds 25
independent columns to the 42 counts. Fixing the other 35 entries
at suitable rational values now determines a solution. Check
positive definiteness after solving, since rounding alone can spoil
both the identity and its sign. The example \texttt{reconstruct.py}
performs this step using rounded data, with no count weights supplied.
The original certificate is checked separately by
\texttt{references/audit15.py} using invariant binary forms.

\newpage
\section{The formal proof}

Lean uses the unnormalized moments
$M(i,j,k)=\sum_p u(p)^iv(p)^jz(p)^k$. Here the
infinitesimal rotation of Section~2 acts by
\[
 E M(i,j,k)=-2j M(i,j-1,k+1)+k M(i+1,j,k-1),
\]
omitting terms with zero coefficient. The formal check at thirteen
nodes expands the seven injection sums by a recurrence with
2,076 states. At fifteen nodes it groups identical labels, checks
2,784 counting states and verifies the expansion of twenty weighted
squares. A polynomial with 6,687 terms provides a primitive for the
resulting identity. The proof checks its derivative coefficient by
coefficient. This makes the identity a theorem about the moments of
arbitrary configurations satisfying the degree-four equations.

For existence the formal proof uses four triangles at twelve nodes
and adds poles in the fourteen-node construction, with the latitudes
chosen for the respective sizes. It checks regular examples at every
size from 16 to 31, then extends this interval by adding sixteen
nodes at a time. Thus the formal proof and Section~6 use different
base cases for the same classification.

\paragraph{Methodology.}
OpenAI Codex was used for the literature search, proof discovery,
certificate generation, independent computational cross-checks,
manuscript preparation and Lean formalization. The ancillary files
include both the rational checkers and the Lean sources. The Lean
replay needs no numerical optimizer or external certificate oracle.

\end{document}